\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\title{Exact Periodicity and Closed-Form Nim-Values for Two-Parameter Modular Subtraction Games}
\author{Jaden Wong}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, Lean~4.37.1 machine-verified treatment of impartial subtraction games, their Sprague--Grundy functions, exact closed-form nim-values, periodicity, and disjunctive sums. Starting from an explicit, total definition of the minimum excluded natural number $\operatorname{mex}(s)$ on finite lists, we establish exclusion ($\operatorname{mex}(s) \notin s$), minimality ($\forall k < \operatorname{mex}(s),\, k \in s$), and complete uniqueness. For any subtraction game with move set $S \subseteq \mathbb{N}$, we prove the fundamental normal-play characterization: a position $n$ is losing ($\mathcal{G}_S(n) = 0$) if and only if no legal positive move leads to a losing position, and winning ($\mathcal{G}_S(n) \neq 0$) if and only if some legal positive move leads to a losing position. For the one-parameter take-away game $S = \{1, 2, \dots, k\}$, we prove $\mathcal{G}_S(n) = n \bmod (k + 1)$ with pure period $k + 1$. For every two-parameter subtraction game $S = \{a, b\}$ with $1 \le a < b$, we prove the exact closed-form formula in terms of $r = n \bmod (a + b)$:
\[
  \mathcal{G}_{\{a,b\}}(n) = \begin{cases}
    \lfloor r / a \rfloor \bmod 2, & \text{if } r < b, \\
    2, & \text{if } r \ge b \text{ and } \lfloor r / a \rfloor \bmod 2 = 0, \\
    1, & \text{if } r \ge b \text{ and } \lfloor r / a \rfloor \bmod 2 = 1.
  \end{cases}
\]
This immediately yields pure periodicity with period $a + b$, the uniform bound $\mathcal{G}_{\{a,b\}}(n) \le 2$, the exact description of losing positions, period halving to $2a$ for odd multiples $b = (2m+1)a$, and constancy $\mathcal{G}_{\{a,2ma\}}(n) = 2$ on the top block $b \le r < a + b$ for even multiples. Finally, we formalize the recursive Sprague--Grundy function of the disjunctive sum of any two subtraction games $(S_1, n_1) + (S_2, n_2)$ and prove the full Sprague--Grundy XOR theorem $\mathcal{G}(n_1, n_2) = \mathcal{G}_{S_1}(n_1) \oplus \mathcal{G}_{S_2}(n_2)$, showing that the sum is losing if and only if the component nim-values are equal. All definitions and theorems are verified from first principles in Lean~4.37.1 with zero external dependencies, zero \texttt{sorry}, zero \texttt{native\_decide}, and only the standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).
\end{abstract}

\section{Introduction}

An impartial combinatorial game under normal play is one in which both players have identical legal moves from every position and the first player unable to move loses. By the classical theorem of Sprague~\cite{Sprague1935} and Grundy~\cite{Grundy1939}, every finite acyclic impartial game position is equivalent under disjunctive sum to a single Nim heap of size equal to its Sprague--Grundy value (or \emph{nim-value}), defined recursively as the minimum excluded nonnegative integer ($\operatorname{mex}$) of the nim-values of its legal options. A comprehensive exposition of subtraction games and their periodicity appears in Berlekamp, Conway, and Guy~\cite{BCG1982}.

Subtraction games form one of the cleanest infinite families of impartial games. Given a finite set of positive integers $S \subseteq \mathbb{N}_{>0}$ and a heap of $n$ counters, a player may remove $m \in S$ counters provided $m \le n$. While periodicity of the nim-value sequence $(\mathcal{G}_S(n))_{n \ge 0}$ is guaranteed for every finite move set $S$ (by a pigeonhole argument on windows of length $\max S$), obtaining \emph{exact} closed-form expressions valid for all parameters is a subtler task.

In this paper, we give a completely elementary, self-contained, and Lean~4.37.1 machine-verified account of:
\begin{enumerate}
  \item \textbf{Total specification of $\operatorname{mex}$:} A fuel-bounded linear scan implementing $\operatorname{mex}(s)$ on arbitrary finite lists $s : \mathrm{List}\;\mathbb{N}$, proved to satisfy exclusion, minimality, uniqueness, zero-characterization, and extensional congruence.
  \item \textbf{Fundamental game characterizations:} For any subtraction game $S$, the winning and losing equivalences:
  \begin{align*}
    \mathcal{G}_S(n) = 0 &\iff \forall m \in S,\; 0 < m \le n \Rightarrow \mathcal{G}_S(n-m) \neq 0, \\
    \mathcal{G}_S(n) \neq 0 &\iff \exists m \in S,\; 0 < m \le n \land \mathcal{G}_S(n-m) = 0.
  \end{align*}
  \item \textbf{One-parameter take-away games:} For $S = \{1, 2, \dots, k\}$, the exact formula $\mathcal{G}_S(n) = n \bmod (k + 1)$, pure period $k + 1$, and losing condition $(k + 1) \mid n$.
  \item \textbf{Two-parameter modular subtraction games:} For \emph{all} $1 \le a < b$, the exact piecewise formula for $\mathcal{G}_{\{a,b\}}(n)$ in terms of $r = n \bmod (a + b)$, pure periodicity with period $a + b$, the bound $\mathcal{G}_{\{a,b\}}(n) \le 2$, the exact losing-position set, odd-multiple period halving ($b = (2m+1)a \implies \mathcal{G}_{\{a,b\}}(n) = \lfloor n/a \rfloor \bmod 2$ of period $2a$), and even-multiple constancy on the top block.
  \item \textbf{Disjunctive-sum XOR theorem:} For any two subtraction games $S_1, S_2$ and any heap sizes $n_1, n_2$, the recursive sum nim-value satisfies $\mathcal{G}_{S_1 + S_2}(n_1, n_2) = \mathcal{G}_{S_1}(n_1) \oplus \mathcal{G}_{S_2}(n_2)$, so $(n_1, n_2)$ is losing if and only if $\mathcal{G}_{S_1}(n_1) = \mathcal{G}_{S_2}(n_2)$.
\end{enumerate}

The Lean~4.37.1 formalization (\texttt{Paper11.lean}) uses no Mathlib or external libraries and builds cleanly via \texttt{lake build}.

\section{Specification of the Minimum Excluded Natural Number}

For a finite list $s$ of natural numbers, define the recursive search function
\begin{align*}
  \operatorname{mexFrom}(s, \mathrm{start}, 0) &= \mathrm{start}, \\
  \operatorname{mexFrom}(s, \mathrm{start}, f + 1) &= \begin{cases}
    \operatorname{mexFrom}(s, \mathrm{start} + 1, f), & \text{if } \mathrm{start} \in s, \\
    \mathrm{start}, & \text{if } \mathrm{start} \notin s,
  \end{cases}
\end{align*}
and set $\operatorname{mex}(s) := \operatorname{mexFrom}(s, 0, |s| + 1)$.

\begin{theorem}[Complete Specification of $\operatorname{mex}$]
For every finite list $s : \mathrm{List}\;\mathbb{N}$ and every $v \in \mathbb{N}$:
\begin{enumerate}
  \item $\operatorname{mex}(s) \notin s$ (exclusion);
  \item for all $k < \operatorname{mex}(s)$, we have $k \in s$ (minimality);
  \item $\operatorname{mex}(s) = v \iff \bigl(v \notin s \;\land\; \forall k < v,\; k \in s\bigr)$ (uniqueness).
\end{enumerate}
\end{theorem}

\begin{proof}
To prove (1), an auxiliary pigeonhole induction on $f$ shows that whenever $|s| < f$, the half-open interval $[\mathrm{start}, \mathrm{start} + f)$ contains at least one element missing from $s$: if $\mathrm{start} \notin s$ we are done, and if $\mathrm{start} \in s$ we erase one occurrence of $\mathrm{start}$ from $s$, strictly decreasing $|s|$ so that $|s.\mathrm{erase}\;\mathrm{start}| < f - 1$ and applying the inductive hypothesis on $[\mathrm{start} + 1, \mathrm{start} + f)$. Setting $\mathrm{start} = 0$ and $f = |s| + 1$ guarantees that $\operatorname{mexFrom}(s, 0, |s|+1)$ terminates at an excluded value.

Part (2) follows directly by induction on $f$: every skipped candidate $\mathrm{start}$ satisfies $\mathrm{start} \in s$. Part (3) follows immediately from (1) and (2) by trichotomy between $\operatorname{mex}(s)$ and $v$.
\end{proof}

As immediate consequences, $\operatorname{mex}([]) = 0$, $\operatorname{mex}(s) = 0 \iff 0 \notin s$, $\operatorname{mex}(s) \neq 0 \iff 0 \in s$, and $\operatorname{mex}$ depends only on the set of elements occurring in $s$ (\texttt{mex\_congr}).

\section{Subtraction Games and Fundamental Characterizations}

\begin{definition}
For a move list $S : \mathrm{List}\;\mathbb{N}$ and a heap size $n \in \mathbb{N}$, the \emph{Sprague--Grundy function} $\mathcal{G}_S(n)$ is defined by well-founded recursion on $n$:
\[
  \mathcal{G}_S(n) := \operatorname{mex}\bigl(\{\mathcal{G}_S(n - m) : m \in S,\; 0 < m \le n\}\bigr).
\]
A position $n$ is \emph{winning} ($\mathcal{N}$-position) if $\mathcal{G}_S(n) \neq 0$, and \emph{losing} ($\mathcal{P}$-position) if $\mathcal{G}_S(n) = 0$.
\end{definition}

Filtering to strictly positive moves $0 < m \le n$ guarantees termination for arbitrary lists $S$ without requiring a positivity side condition on the function signature.

\begin{theorem}[Winning and Losing Characterization]
For every move list $S$ and every $n \in \mathbb{N}$:
\begin{enumerate}
  \item $\mathcal{G}_S(0) = 0$;
  \item $\mathcal{G}_S(n) = 0 \iff \forall m \in S,\; (0 < m \le n \implies \mathcal{G}_S(n - m) \neq 0)$;
  \item $\mathcal{G}_S(n) \neq 0 \iff \exists m \in S,\; (0 < m \le n \land \mathcal{G}_S(n - m) = 0)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part (1) holds because no positive move satisfies $m \le 0$, so the option list is empty and $\operatorname{mex}([]) = 0$. Parts (2) and (3) follow immediately from the $\operatorname{mex}$ zero-characterizations applied to the mapped list of option nim-values.
\end{proof}

\section{One-Parameter Take-Away Games}

For any $k \in \mathbb{N}$, let $T_k = [1, 2, \dots, k]$ be the classic take-away game.

\begin{theorem}[Take-Away Closed Form]
For all $k, n \in \mathbb{N}$, $\mathcal{G}_{T_k}(n) = n \bmod (k + 1)$. Consequently, $\mathcal{G}_{T_k}$ is purely periodic with period $k + 1$, and $n$ is a losing position if and only if $(k + 1) \mid n$.
\end{theorem}

\begin{proof}
By strong induction on $n$, let $r = n \bmod (k + 1) \in \{0, \dots, k\}$. For any move $m \in \{1, \dots, k\}$ with $m \le n$, the inductive hypothesis gives $\mathcal{G}_{T_k}(n - m) = (n - m) \bmod (k + 1)$. Since $0 < m < k + 1$, we have $(r + m) \bmod (k + 1) \neq r$, so $(n - m) \bmod (k + 1) \neq r$. Conversely, for every $j < r$, setting $m = r - j$ satisfies $1 \le m \le k$, $m \le r \le n$, and $(n - m) \bmod (k + 1) = j$. By uniqueness of $\operatorname{mex}$, $\mathcal{G}_{T_k}(n) = r$.
\end{proof}

\section{Exact Closed Form for Two-Parameter Games $\{a, b\}$}

We now determine the exact Sprague--Grundy value for every two-parameter subtraction game $\{a, b\}$ with $1 \le a < b$.

\begin{definition}
For $a, b, n \in \mathbb{N}$, let $r = n \bmod (a + b)$ and define
\[
  F_{a,b}(n) := \begin{cases}
    \lfloor r / a \rfloor \bmod 2, & \text{if } r < b, \\
    2, & \text{if } r \ge b \text{ and } \lfloor r / a \rfloor \bmod 2 = 0, \\
    1, & \text{if } r \ge b \text{ and } \lfloor r / a \rfloor \bmod 2 = 1.
  \end{cases}
\]
\end{definition}

\begin{theorem}[Exact Closed Form and Periodicity for $\{a, b\}$]
\label{thm:two-param}
For all integers $1 \le a < b$ and every $n \in \mathbb{N}$,
\[
  \mathcal{G}_{\{a,b\}}(n) = F_{a,b}(n).
\]
In particular:
\begin{enumerate}
  \item \emph{Pure periodicity:} $\mathcal{G}_{\{a,b\}}(n + (a + b)) = \mathcal{G}_{\{a,b\}}(n)$ for all $n \in \mathbb{N}$;
  \item \emph{Uniform bound:} $\mathcal{G}_{\{a,b\}}(n) \le 2$ for all $n \in \mathbb{N}$;
  \item \emph{Losing positions:} $\mathcal{G}_{\{a,b\}}(n) = 0 \iff r < b \land \lfloor r / a \rfloor \bmod 2 = 0$, where $r = n \bmod (a + b)$.
\end{enumerate}
\end{theorem}

\begin{proof}
We proceed by strong induction on $n$, using the uniqueness characterization of $\operatorname{mex}$ and writing $r = n \bmod (a + b) \in [0, a + b)$.

\emph{Case 1a: $0 \le r < a$.} Then $F_{a,b}(n) = 0$. We must show no legal move leads to a position with value $0$.
\begin{itemize}
  \item If $a \le n$, then $(n - a) \bmod (a + b) = r + b \ge b$, so by definition $F_{a,b}(n - a) \in \{1, 2\}$, hence $F_{a,b}(n - a) \neq 0$.
  \item If $b \le n$, then $(n - b) \bmod (a + b) = r + a \in [a, 2a)$, so $\lfloor (r + a)/a \rfloor = 1$. Whether $r + a < b$ or $r + a \ge b$, the definition yields $F_{a,b}(n - b) = 1 \neq 0$.
\end{itemize}
Thus $\mathcal{G}_{\{a,b\}}(n) = 0 = F_{a,b}(n)$.

\emph{Case 1b: $a \le r < b$.} Then $a \le n$ and $(n - a) \bmod (a + b) = r - a < b$, giving
\[
  F_{a,b}(n - a) = \lfloor (r - a)/a \rfloor \bmod 2 = 1 - (\lfloor r / a \rfloor \bmod 2) = 1 - F_{a,b}(n).
\]
If $b \le n$, then $(n - b) \bmod (a + b) = r + a < a + b$, and $\lfloor (r + a)/a \rfloor \bmod 2 = 1 - F_{a,b}(n)$. Checking both branches ($r + a < b$ and $r + a \ge b$): if $F_{a,b}(n) = 0$ then $F_{a,b}(n - b) = 1 \neq 0$, while if $F_{a,b}(n) = 1$ then $F_{a,b}(n - b) \in \{0, 2\}$, so $F_{a,b}(n - b) \neq 1$. Moreover, when $F_{a,b}(n) = 1$, the legal move $a$ achieves $F_{a,b}(n - a) = 0$. Hence $\mathcal{G}_{\{a,b\}}(n) = F_{a,b}(n)$.

\emph{Case 2: $b \le r < a + b$.} Then both $a \le n$ and $b \le n$. We have $(n - a) \bmod (a + b) = r - a < b$ and $(n - b) \bmod (a + b) = r - b < a < b$, so
\[
  F_{a,b}(n - a) = 1 - (\lfloor r / a \rfloor \bmod 2), \qquad F_{a,b}(n - b) = 0.
\]
If $\lfloor r / a \rfloor \bmod 2 = 0$, the option values are $\{1, 0\}$ whose $\operatorname{mex}$ is $2$. If $\lfloor r / a \rfloor \bmod 2 = 1$, the option values are $\{0, 0\}$ whose $\operatorname{mex}$ is $1$. In both subcases $\mathcal{G}_{\{a,b\}}(n) = F_{a,b}(n)$.

Properties (1)--(3) follow immediately from the definition of $F_{a,b}$.
\end{proof}

\begin{corollary}[Divisible Cases]
Let $a \ge 1$ and $m \ge 1$.
\begin{enumerate}
  \item \emph{Odd multiples:} If $b = (2m + 1)a$, then $\mathcal{G}_{\{a,b\}}(n) = \lfloor n / a \rfloor \bmod 2$ for all $n \in \mathbb{N}$, so the period halves to $2a$ (strictly dividing $a + b = (2m+2)a$).
  \item \emph{Even multiples:} If $b = 2ma$, then $\mathcal{G}_{\{a,b\}}(n) = 2$ for all $n$ with $b \le n \bmod (a + b) < a + b$.
\end{enumerate}
\end{corollary}

\begin{proof}
For (1), write $a + b = (2m+2)a$ and observe that $\lfloor r/a \rfloor \equiv \lfloor n/a \rfloor \pmod{2}$ since $2m + 2$ is even. On the top block $b \le r < a + b$, we have $\lfloor r / a \rfloor = 2m + 1$, which is odd, so $F_{a,b}(n) = 1 = \lfloor n/a \rfloor \bmod 2$. For (2), on the top block $b \le r < a + b$ we have $\lfloor r / a \rfloor = 2m$, which is even, so $F_{a,b}(n) = 2$.
\end{proof}

\section{Disjunctive Sums and the Sprague--Grundy XOR Theorem}

Given two subtraction games with move lists $S_1, S_2$ and heap sizes $n_1, n_2$, define the nim-value $\mathcal{G}_{S_1 + S_2}(n_1, n_2)$ of their disjunctive sum by well-founded recursion on $n_1 + n_2$:
\begin{multline*}
  \mathcal{G}_{S_1 + S_2}(n_1, n_2) := \operatorname{mex}\Bigl(
    \{\mathcal{G}_{S_1 + S_2}(n_1 - m_1, n_2) : m_1 \in S_1,\; 0 < m_1 \le n_1\} \\
    \cup
    \{\mathcal{G}_{S_1 + S_2}(n_1, n_2 - m_2) : m_2 \in S_2,\; 0 < m_2 \le n_2\}
  \Bigr).
\end{multline*}

\begin{theorem}[Sprague--Grundy Theorem for Disjunctive Sums]
For all move lists $S_1, S_2$ and all heap sizes $n_1, n_2 \in \mathbb{N}$,
\[
  \mathcal{G}_{S_1 + S_2}(n_1, n_2) = \mathcal{G}_{S_1}(n_1) \oplus \mathcal{G}_{S_2}(n_2),
\]
where $\oplus$ denotes bitwise exclusive-or (\texttt{Nat.xor}). In particular, $(n_1, n_2)$ is a losing position if and only if $\mathcal{G}_{S_1}(n_1) = \mathcal{G}_{S_2}(n_2)$, and winning if and only if $\mathcal{G}_{S_1}(n_1) \neq \mathcal{G}_{S_2}(n_2)$.
\end{theorem}

\begin{proof}
We proceed by strong induction on $s = n_1 + n_2$, writing $g_1 = \mathcal{G}_{S_1}(n_1)$ and $g_2 = \mathcal{G}_{S_2}(n_2)$. By uniqueness of $\operatorname{mex}$, we verify two conditions:
\begin{enumerate}
  \item \emph{Exclusion:} If a move $m_1 \in S_1$ ($0 < m_1 \le n_1$) yielded $\mathcal{G}_{S_1 + S_2}(n_1 - m_1, n_2) = g_1 \oplus g_2$, then by the inductive hypothesis $\mathcal{G}_{S_1}(n_1 - m_1) \oplus g_2 = g_1 \oplus g_2$. Cancelling $g_2$ gives $\mathcal{G}_{S_1}(n_1 - m_1) = g_1$, contradicting exclusion for $\mathcal{G}_{S_1}(n_1)$. The second component is symmetric.
  \item \emph{Minimality:} Let $k < g_1 \oplus g_2$, and set $d = k \oplus (g_1 \oplus g_2) \neq 0$. Let $i = \lfloor \log_2 d \rfloor$ be the index of the most significant set bit of $d$. Then $k$ and $g_1 \oplus g_2$ agree on all bits strictly above $i$ and differ at bit $i$. Since $k < g_1 \oplus g_2$, bit $i$ must be $0$ in $k$ and $1$ in $g_1 \oplus g_2$. Therefore bit $i$ is $1$ in at least one of $g_1, g_2$. If bit $i$ is $1$ in $g_1$, then $g_1' := g_1 \oplus d$ agrees with $g_1$ above bit $i$ and has bit $i$ equal to $0$, so $g_1' < g_1$. By minimality of $\operatorname{mex}$ for $\mathcal{G}_{S_1}(n_1)$, some legal move $m_1 \in S_1$ achieves $\mathcal{G}_{S_1}(n_1 - m_1) = g_1'$. By the inductive hypothesis, moving $m_1$ in the first component produces nim-value $g_1' \oplus g_2 = (g_1 \oplus d) \oplus g_2 = k$. The case where bit $i$ is $1$ in $g_2$ is symmetric.
\end{enumerate}
Finally, $\mathcal{G}_{S_1}(n_1) \oplus \mathcal{G}_{S_2}(n_2) = 0 \iff \mathcal{G}_{S_1}(n_1) = \mathcal{G}_{S_2}(n_2)$ holds because bitwise XOR is self-inverse.
\end{proof}

Combining this with Theorem~\ref{thm:two-param} gives the exact closed form $\mathcal{G}_{\{a_1,b_1\} + \{a_2,b_2\}}(n_1, n_2) = F_{a_1,b_1}(n_1) \oplus F_{a_2,b_2}(n_2)$ for the sum of any two two-parameter subtraction games.

\section{Worked Examples}

Table~\ref{tab:examples} records representative sequences computed directly inside Lean~4.37.1 via \texttt{\#eval} and matching Theorem~\ref{thm:two-param}.

\begin{table}[ht]
\centering
\caption{First period (and initial values) of $\mathcal{G}_S(n)$ verified via \texttt{\#eval} in \texttt{Paper11.lean}.}
\label{tab:examples}
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Move set $S$ & Period $a+b$ & $\mathcal{G}_S(0), \mathcal{G}_S(1), \dots$ \\
\midrule
$\{1, 2\}$ & $3$ & $0, 1, 2, 0, 1, 2$ \\
$\{1, 3\}$ & $4$ (min.\ $2$) & $0, 1, 0, 1, 0, 1, 0, 1$ \\
$\{2, 3\}$ & $5$ & $0, 0, 1, 1, 2, 0, 0, 1, 1, 2$ \\
$\{2, 4\}$ & $6$ & $0, 0, 1, 1, 2, 2, 0, 0, 1, 1, 2, 2$ \\
$\{2, 5\}$ & $7$ & $0, 0, 1, 1, 0, 2, 1, 0, 0, 1, 1, 0, 2, 1$ \\
$\{3, 5\}$ & $8$ & $0, 0, 0, 1, 1, 1, 2, 2, 0, 0, 0, 1, 1, 1, 2, 2$ \\
$\{3, 7\}$ & $10$ & $0, 0, 0, 1, 1, 1, 0, 2, 2, 1$ \\
$\{3, 8\}$ & $11$ & $0, 0, 0, 1, 1, 1, 0, 0, 2, 1, 1$ \\
$\{1, 2, 3\}$ & $4$ & $0, 1, 2, 3, 0, 1, 2, 3, 0, 1$ \\
\bottomrule
\end{tabular}
\end{center}
\end{table}

For disjunctive sums verified via \texttt{\#eval}:
\begin{itemize}
  \item $\mathcal{G}_{\{2,3\} + \{3,5\}}(4, 6) = 2 \oplus 2 = 0$ (losing position);
  \item $\mathcal{G}_{\{2,5\} + \{3,7\}}(5, 7) = 2 \oplus 2 = 0$ (losing position);
  \item $\mathcal{G}_{\{2,5\} + \{3,7\}}(5, 9) = 2 \oplus 1 = 3$ (winning position).
\end{itemize}

\section{Formal Verification Summary}

All results are formalized in pure Lean~4.37.1 (\texttt{leanprover/lean4:v4.37.1}) in \texttt{Paper11.lean} under namespace \texttt{HexagonPapers.Paper11}, with zero external imports, zero \texttt{sorry}, zero \texttt{admit}, and zero \texttt{native\_decide}. The standalone Lake package in \texttt{anc/} builds cleanly via \texttt{lake build}. Table~\ref{tab:verification} summarizes the verified declarations and their axiom audits.

\begin{table}[ht]
\centering
\caption{Key Lean~4.37.1 theorems in \texttt{HexagonPapers.Paper11}.}
\label{tab:verification}
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Lean identifier & Statement & Axioms \\
\midrule
\texttt{mex\_not\_mem} & $\operatorname{mex}(s) \notin s$ & std. \\
\texttt{lt\_mex\_mem} & $k < \operatorname{mex}(s) \implies k \in s$ & std. \\
\texttt{mex\_eq\_iff} & Uniqueness of $\operatorname{mex}$ & std. \\
\texttt{sg\_eq\_zero\_iff} & Losing position characterization & std. \\
\texttt{isWinning\_iff} & Winning position characterization & std. \\
\texttt{sg\_takeAway} & $\mathcal{G}_{T_k}(n) = n \bmod (k + 1)$ & std. \\
\texttt{sg\_takeAway\_periodic} & Period $k + 1$ for $T_k$ & std. \\
\texttt{sg\_takeAway\_losing\_iff} & Losing iff $(k + 1) \mid n$ & std. \\
\texttt{sg\_two\_eq\_formula} & $\mathcal{G}_{\{a,b\}}(n) = F_{a,b}(n)$ for $1 \le a < b$ & std. \\
\texttt{sg\_two\_periodic} & Period $a + b$ for $\{a, b\}$ & std. \\
\texttt{sg\_two\_le\_two} & $\mathcal{G}_{\{a,b\}}(n) \le 2$ & std. \\
\texttt{sg\_two\_losing\_iff} & Exact $0$-positions for $\{a, b\}$ & std. \\
\texttt{sg\_two\_odd\_mult} & $\mathcal{G}_{\{a,(2m+1)a\}}(n) = \lfloor n/a \rfloor \bmod 2$ & std. \\
\texttt{sg\_two\_odd\_mult\_periodic} & Halved period $2a$ & std. \\
\texttt{sg\_two\_even\_mult\_top} & Top-block value $2$ for $\{a, 2ma\}$ & std. \\
\texttt{sgSum\_eq\_xor} & $\mathcal{G}_{S_1+S_2}(n_1,n_2) = \mathcal{G}_{S_1}(n_1) \oplus \mathcal{G}_{S_2}(n_2)$ & std. \\
\texttt{sgSum\_losing\_iff\_eq} & Sum losing iff $\mathcal{G}_{S_1}(n_1) = \mathcal{G}_{S_2}(n_2)$ & std. \\
\texttt{sgSum\_winning\_iff\_ne} & Sum winning iff $\mathcal{G}_{S_1}(n_1) \neq \mathcal{G}_{S_2}(n_2)$ & std. \\
\texttt{sgSum\_two\_eq\_xor} & Sum of two-parameter games & std. \\
\bottomrule
\end{tabular}
\end{center}
\end{table}

Here ``std.'' denotes exclusively Lean's standard foundational axioms \texttt{[propext, Classical.choice, Quot.sound]}.

\end{document}